\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{tikz}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The covering radius of even unimodular lattices is at most sqrt(n/8)},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={A sharp covering bound for the dual of an even lattice},
  pdfkeywords={Covering radius, even unimodular lattices, theta series, geometry of numbers},
  pdflang={en}
}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathbb H}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tht}{\vartheta}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\D}{\mathcal D}
\begin{document}
\title{\texorpdfstring{The covering radius of even unimodular lattices\\is at most $\sqrt{n/8}$}{The covering radius of even unimodular lattices is at most sqrt(n/8)}}
\toctitle{The covering radius of even unimodular lattices is at most sqrt(n/8)}
\titlerunning{The covering radius of even unimodular lattices is at most $\sqrt{n/8}$}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{15 December 2026}
\maketitle

\begin{abstract}
We prove the conjecture of Alahmadi, Deza, Dutour Sikiri\'c and Sol\'e
that the squared covering radius of every even unimodular lattice of rank
$n$ is at most $n/8$. More generally, we prove $\mu(K^*)^2\le n/8$
for every even lattice $K$ of rank $n$, with equality precisely when
$K$ contains $n$ mutually orthogonal vectors of squared norm two.
The proof applies the maximum modulus principle to a quotient of theta
series. Evenness identifies two sides of the region of comparison,
and the triangle inequality controls the other two.
\keywords{Covering radius \and Even unimodular lattices \and Theta series}
\end{abstract}

\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{MSC 2020.} 11H31, 11H06.\par\smallskip
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT},
carried out most of the work reported in this paper. This included developing
the proofs, checking the calculations, and drafting the manuscript.
The author has not yet independently verified all parts of this work.
\end{minipage}\par

\section{The covering problem}

How far can a point lie from an even unimodular lattice?
After computing the covering radii of several Niemeier lattices in
dimension~$24$, Alahmadi, Deza, Dutour Sikiri\'c and Sol\'e
\cite[Open Problem~2.2(ii)]{ADDS} proposed the upper bound $n/8$ for
the squared radius in dimension~$n$. We prove this bound and determine
all cases of equality.

For a full lattice $L=B\Z^n\subset\R^n$ write
\[
 d_L(x)=\min_{v\in L}\|x-v\|,\qquad
 \mu(L)=\max_{x\in\R^n}d_L(x),\qquad
 L^*=\{u\in\R^n:\ip{u}{v}\in\Z\ \text{for all }v\in L\}.
\]
The covering radius $\mu(L)$ exists since $d_L$ is $L$-periodic and
$1$-Lipschitz by the triangle inequality. The dual $L^*=B^{-\mathsf T}\Z^n$
has covolume $1/\vol(L)$, where $\vol(L)=|\det B|$.
A lattice $K$ is \emph{even} if $\|u\|^2\in2\Z$ for all $u\in K$.
Then $2\ip{u}{v}=\|u+v\|^2-\|u\|^2-\|v\|^2\in2\Z$ for $u,v\in K$,
so $K\subseteq K^*$. If also $\vol(K)=1$, then $K=K^*$ and we call
$K$ \emph{even unimodular}. A \emph{root} is a lattice vector of squared norm two.

\begin{theorem}\label{thm:main}
For every even lattice $K$ of rank $n\ge1$ in $\R^n$,
\begin{equation}\label{eq:bound}
                             \mu(K^*)^2\le n/8 .
\end{equation}
Equality holds if and only if $K$ contains $n$ mutually orthogonal roots.
More precisely, $d_{K^*}(x)^2=n/8$ if and only if there are such roots
$r_1,\ldots,r_n$ with
\begin{equation}\label{eq:frame}
          \ip{x}{r_j}\in\Z+\tfrac12\qquad(1\le j\le n).
\end{equation}
\end{theorem}

In particular, taking $K=L=L^*$ proves $\mu(L)^2\le n/8$ for every
even unimodular lattice. To see sharpness, put
\[
 D_8=\{u\in\Z^8:\textstyle\sum_j u_j\in2\Z\},\qquad
 h=(\tfrac12,\ldots,\tfrac12),\qquad E_8=D_8\cup(h+D_8).
\]
Since $2h\in D_8$, $\|h\|^2=2$ and $\ip{h}{D_8}\subseteq\Z$, this
is an even lattice. The indices $[\Z^8:D_8]=[E_8:D_8]=2$ give
$\vol(E_8)=1$. The eight roots $e_{2j-1}\pm e_{2j}$ for $1\le j\le4$
are mutually orthogonal. Taking orthogonal sums of $E_8$
gives equality in every dimension $8m$.

\section{A quotient of theta series}\label{sec:theta}

Fix an even lattice $K$, let $L=K^*$, and fix $x\in\R^n$. Put
$d=n/8$ and $V=\vol(K)$. For $z$ in the upper half-plane $\HH$ write
$q=e^{\pi i z}$, with $q^b=e^{\pi i b z}$ for real $b$, and put $Sz=-1/z$.
Define
\[
 \Theta_x(z)=\sum_{v\in L+x}q^{\|v\|^2},\qquad
 \Xi_x(z)=\sum_{u\in K} e^{2\pi i\ip{u}{x}}q^{\|u\|^2}.
\]
Since $-L=L$, the smallest exponent in $\Theta_x$ is $d_L(x)^2$. Both sums converge
absolutely and uniformly for $\im z\ge b>0$ and are holomorphic on $\HH$.
Indeed, for any invertible $B$, we have $\|Bm+x\|\ge c\|m\|-\|x\|$ for some $c>0$, so a convergent
Gaussian sum over $\Z^n$ bounds the tails.

\paragraph{Gaussian inversion.}
For any full lattice $K$ we have
\begin{equation}\label{eq:poisson}
                   \Theta_x(Sw)=V(-iw)^{n/2}\Xi_x(w),
\end{equation}
where $(-iw)^{1/2}>0$ on the positive imaginary axis.
To see this, first take $w=it$, $t>0$. With Fourier kernel
$e^{-2\pi i\ip{u}{y}}$, the transform of $g_t(y)=e^{-\pi\|y\|^2/t}$
is $t^{n/2}e^{-\pi t\|u\|^2}$. Indeed, for $t=1$ in one dimension
the transform $I$ satisfies $I'(s)=-2\pi s I(s)$ by integration by
parts, and $I(0)=1$ by squaring the integral and using polar coordinates.
Scaling and taking products yield the formula.

As a periodic function of $x$, the sum $\sum_{v\in L}g_t(x+v)$ has
Fourier coefficient at $u\in K$ given by
\[
 \frac1{\vol(L)}\int_F\sum_{v\in L}g_t(x+v)e^{-2\pi i\ip{u}{x}}\,dx
 = V\int_{\R^n}g_t(y)e^{-2\pi i\ip{u}{y}}\,dy
 = Vt^{n/2}e^{-\pi t\|u\|^2}.
\]
Here the translates of a fundamental parallelepiped $F$ tile space up
to boundaries and $\ip{u}{v}\in\Z$. The Fourier series converges
absolutely and equals the periodic sum. For uniqueness, pass to basis
coordinates and convolve the difference with the product of the kernels
$m^{-1}|\sum_{j=0}^{m-1}e^{2\pi ijs}|^2$ in each coordinate.
These convolutions vanish because all Fourier coefficients vanish.
They converge uniformly to the difference by uniform continuity,
since each kernel is nonnegative, has integral one on $[0,1]$ and tends
uniformly to zero away from $\Z$ by the geometric sum formula.
This proves \eqref{eq:poisson} on the imaginary axis. The identity
theorem gives the result on $\HH$.

\paragraph{The denominator.}
Following \cite{DLMF}, write
\[
 \tht_2(z)=\sum_{j\in\Z}q^{(j+1/2)^2},\qquad
 \tht_3(z)=\sum_{j\in\Z}q^{j^2},\qquad
 \tht_4(z)=\sum_{j\in\Z}(-1)^j q^{j^2}.
\]
For $\boldsymbol\tht=(\tht_2,\tht_3,\tht_4)$, we have
\begin{align*}
 \boldsymbol\tht(z+1)&=(e^{\pi i/4}\tht_2(z),\tht_4(z),\tht_3(z)),\\
 \boldsymbol\tht(Sz)&=(-iz)^{1/2}(\tht_4(z),\tht_3(z),\tht_2(z)).
\end{align*}
The first identity follows from parity. For the second, apply
\eqref{eq:poisson} to $\Z$ with shifts $1/2$ and $0$, then use
$S^2z=z$ and $(-iz)^{1/2}(-iSz)^{1/2}=1$.

None of these functions vanishes in $\HH$. Indeed, integer translations
and $S$ take any $z$ to a point with $|\re z|\le1/2$ and $|z|\ge1$.
To verify this, choose an image of greatest height and translate it into
the strip. A greatest height exists since every image has height
$\im z/|cz+e|^2$ for integers $c,e$ by the determinant-one formula for
fractional linear maps, and only finitely many pairs satisfy $|cz+e|\le1$.
Inversion would increase the height if the resulting modulus were less
than one. In this region $\rho=|q|\le e^{-\pi\sqrt3/2}<1/10$, so
\[
 |\tht_j(z)-1|\le \frac{2\rho}{1-\rho}\quad(j=3,4),\qquad
 \left|\frac{\tht_2(z)}{2q^{1/4}}-1\right|
 \le\sum_{k\ge1}\rho^{k(k+1)}\le\frac{\rho^2}{1-\rho^2}.
\]
Both bounds are less than one, and the transformations carry a zero
of any of the three functions to a zero of one of them in this region.

\paragraph{Two boundary relations.}
We choose a denominator whose leading exponent is $d$. Set
\begin{equation}\label{eq:quot}
 a(z)=\tfrac12\tht_2(z/2)=q^{1/8}\sum_{j\ge0}q^{j(j+1)/2},
 \qquad R(z)=\frac{\Theta_x(z)}{a(z)^n}.
\end{equation}
Thus $R$ is holomorphic on $\HH$ and $R(it)>0$ for $t>0$.
Since $a(z+2)=e^{\pi i/4}a(z)$, the triangle inequality gives
\begin{equation}\label{eq:side}
                    |R(\pm2+it)|\le R(it).
\end{equation}
On the other hand $a(Sw)=(-iw/2)^{1/2}\tht_4(2w)$, so
\begin{equation}\label{eq:circle}
          R(Sw)=C\,\frac{\Xi_x(w)}{\tht_4(2w)^n},\qquad C=2^{n/2}V .
\end{equation}
Here we use evenness. All exponents $\|u\|^2$ in $\Xi_x$
are even integers, so $R(S(w+1))=R(Sw)$.
In fact \eqref{eq:circle} is holomorphic in $e^{2\pi i w}$ at zero
with value $C$, since both series in the quotient have constant term one.

\section{The covering bound}\label{sec:max}

If $d_L(x)^2>d$, then $R$ tends to zero at infinite height.
We will see that this contradicts the maximum modulus principle.
The key is to apply it on the region
\begin{equation}\label{eq:region}
 \D=\{z\in\HH:|\re z|\le2,\ |\re(Sz)|\le\tfrac12\}.
\end{equation}
The two vertical sides are controlled by \eqref{eq:side}, while the
two circular sides are identified by \eqref{eq:circle}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\definecolor{edge}{HTML}{15635F}
\definecolor{arcside}{HTML}{264678}
\foreach \offset/\sidecolor/\curvecolor/\leftnum/\rightnum/\labeltext in
 {0/edge/arcside/{-2}/{2}/{z\in\D},
  7.7/arcside/edge/{-\tfrac12}/{\tfrac12}/{w\in S\D}}{
 \begin{scope}[shift={(\offset,0)},scale=1.48]
 \fill[blue!5] (-2,1.97)--(-2,0) arc(180:0:1) arc(180:0:1)--(2,1.97)--cycle;
 \draw[black!55,thin] (-2.26,0)--(2.26,0);
 \draw[black!45,densely dashed,thin] (0,0)--(0,1.97);
 \draw[\sidecolor,line width=.9pt] (-2,0)--(-2,1.97) (2,0)--(2,1.97);
 \draw[\curvecolor,line width=.9pt] (-2,0) arc(180:0:1) arc(180:0:1);
 \foreach \x/\lab in {-2/\leftnum,0/0,2/\rightnum}{
   \fill[white,draw=black,line width=.45pt] (\x,0) circle[radius=1.35pt];
   \node[below=1.6pt] at (\x,0) {$\lab$};}
 \node[fill=blue!5,inner sep=2pt] at (0,1.42) {$\labeltext$};
 \end{scope}
}
\node at (3.85,1.74) {$\overset{S}{\longleftrightarrow}$};
\end{tikzpicture}
\caption{The region $\D$ and its image under $w=-1/z$, drawn at four
times the scale. Inversion takes the semicircles of radius one centered at
$\pm1$ to the lines $\re w=\mp1/2$, which differ by one period of $R(Sw)$.}\label{fig:region}
\end{figure}

\begin{lemma}\label{lem:max}
Suppose $d_L(x)^2\ge d$ and put $N=\#\{v\in L+x:\|v\|^2=d\}$. Then
\[
                        N=\sup_{z\in\D}|R(z)|\ge C>0.
\]
\end{lemma}

\begin{proof}
We first examine the ends of $\D$ in Fig.~\ref{fig:region}.
Write $z=s+it$. As $t\to\infty$, we have $R(z)\to N$ uniformly in $s$.
Indeed $q^{-d}a(z)^n\to1$ and
\[
  \big|q^{-d}\Theta_x(z)-N\big|\le
  \sum_{\substack{v\in L+x\\ \|v\|^2>d}}
       e^{-\pi t(\|v\|^2-d)}\longrightarrow0
\]
by domination by the sum at $t=1$. Here we used $d_L(x)^2\ge d$.

For $z\in\D$ the second condition in \eqref{eq:region} says
$|s|(2-|s|)\le t^2$. Thus the only possible limits on the real axis
are $0$ and $\pm2$. Near $0$ we have $s=O(t^2)$, so $\im(Sz)\to\infty$
and $R(z)\to C$ by \eqref{eq:circle}. Near either of $\pm2$, write
$z=\pm2+u$, where $u=it+O(t^2)$. Then $w=Su$ satisfies
$|w|\sim\im w\sim 1/t$. Inverting the denominator gives
\[
 |a(z)|=|a(u)|=(|w|/2)^{1/2}|\tht_4(2w)|\sim(2t)^{-1/2}\sim a(it).
\]
Since $|\Theta_x(z)|\le\Theta_x(it)$, this shows
$\limsup |R(z)|\le C$ at both ends.

\smallskip\noindent\emph{Where a maximum can occur.}
These limits and compactness away from the ends show that
$M=\sup_{\D}|R|$ is finite and $M\ge C>0$. If $R$ is constant, the
limits give $M=N=C$. Otherwise the maximum modulus principle rules
out a maximum in the interior. By \eqref{eq:side}, a maximum on a
vertical side would give one on the imaginary axis, in the interior.

On a circular side, $w=Sz$ has real part $\pm1/2$. We have
\[
        |\re(Sw)|=|\re(S(w\mp1))|=\frac{1/2}{1/4+(\im w)^2}<2.
\]
Thus, in a small disk around $w$, the half inside the strip
$|\re w|\le1/2$ lies in $S\D$, and translation by $\mp1$ takes the
other half into $S\D$. By periodicity, $|R\circ S|\le M$ on the
whole disk. A maximum at its center would again force constancy.

We also have $M>C$. Indeed, for $\im w>1$ an integer translation
takes $w$ into $S\D$, since $|Sw|<1$ throughout that half-plane. Hence \eqref{eq:circle},
viewed as a holomorphic function of $e^{2\pi i w}$, is bounded by
$M$ in a disk about zero and has value $C$ at its center.
If $M=C$, the maximum modulus principle gives constancy.
All three real ends have now been excluded. A sequence along which
$|R|$ tends to $M$ must therefore tend to infinite height, so
$M=N$.\qed
\end{proof}

\paragraph{Proof of \eqref{eq:bound}.}
If $d_L(x)^2>d$, there are no vectors of squared norm $d$ in $L+x$.
This contradicts $N>0$ in Lemma~\ref{lem:max}. Thus $d_L(x)^2\le n/8$
for every $x$, proving \eqref{eq:bound}.

\section{The equality case}

Suppose $d_L(x)^2=d$. Lemma~\ref{lem:max} gives $|R(z)|\le N$ throughout
$\D$, with $R(it)\to N$ as $t\to\infty$. We first show that this
forces $R$ to be constant.

\paragraph{The first differing coefficient.}
If $R$ were nonconstant, $\Theta_x-N a^n$ would have a first nonzero term
$cq^{d+\lambda}$ with $\lambda>0$ and $c$ real. Indeed both series
have locally finite sets of exponents bounded below by $d$, and
the terms at $d$ cancel. Dividing by $a^n$ gives, uniformly in $s$,
\begin{equation}\label{eq:first}
 R(s+it)=N+c\,e^{\pi i\lambda s}e^{-\pi\lambda t}
                      +o(e^{-\pi\lambda t})\qquad(t\to\infty).
\end{equation}
The error estimate follows by the same domination as above.
Since $R(it)\le N$, we must have $c<0$. Such a coefficient can
only come from $-Na^n$, because $\Theta_x$ has positive coefficients.
By \eqref{eq:quot} this forces $\lambda$ to be a positive integer.
Now $1/\lambda+it\in\D$ for large $t$, and taking $s=1/\lambda$
in \eqref{eq:first} reverses the sign of the correction. Thus
$\re R(1/\lambda+it)>N$, a contradiction.
Consequently $R$ is constant, with value $C$ by \eqref{eq:circle}.
Substituting in \eqref{eq:quot} and \eqref{eq:circle} yields
\begin{equation}\label{eq:rigid}
            \Theta_x(z)=C a(z)^n,\qquad
            \Xi_x(z)=\tht_4(2z)^n .
\end{equation}
\paragraph{Orthogonal roots.}
Every squared norm in $L+x$
belongs to $d+\Z$ by the first identity in \eqref{eq:rigid} and
\eqref{eq:quot}. Indeed a first discrepancy between the two series would
dominate their difference on the imaginary axis at large height.
Since $K\subseteq L$, for each $u\in K$ we obtain
\[
          2\ip{x}{u}=\|x+u\|^2-\|x\|^2-\|u\|^2\in\Z .
\]
Thus $\chi(u)=e^{2\pi i\ip{u}{x}}$ is a character of $K$ with values in
$\{1,-1\}$. Comparing the coefficients of $q^2$ in the second identity
of \eqref{eq:rigid}, using $\tht_4(2z)=1-2q^2+O(|q|^8)$, gives
\begin{equation}\label{eq:roots}
              \sum_{\substack{r\in K\\\|r\|^2=2}}\chi(r)=-2n .
\end{equation}

Choose a root $\alpha$ with $\chi(\alpha)=-1$.
For any root $r\ne\pm\alpha$, integrality and strict Cauchy--Schwarz
give $\ip{r}{\alpha}\in\{0,1,-1\}$. The reflection
$r\mapsto r-\ip{r}{\alpha}\alpha$ preserves $K$ and lengths.
For $\ip{r}{\alpha}=\pm1$ it pairs $r$ with a distinct root of opposite
character, since
\[
 \chi(r-\ip{r}{\alpha}\alpha)=\chi(r)\chi(\alpha)^{-\ip{r}{\alpha}}
                            =-\chi(r).
\]
These pairs cancel in \eqref{eq:roots}, and $\pm\alpha$ contribute $-2$.
The sum over roots perpendicular to $\alpha$ is therefore $-2(n-1)$.

We can repeat this argument within the perpendicular space, since
reflection in a new root fixes all the previous choices. After $j$
choices the sum over roots perpendicular to all of them is $-2(n-j)$.
As long as $j<n$ the sum is negative, so another root with character
$-1$ exists. The resulting $n$ mutually orthogonal roots satisfy
\eqref{eq:frame}.

\paragraph{The converse.}
Let $r_1,\ldots,r_n$ be mutually orthogonal roots of $K$.
For any $x$ satisfying \eqref{eq:frame} and $v\in K^*$, orthogonality gives
\[
             \|x-v\|^2=\tfrac12\sum_{j=1}^n\ip{x-v}{r_j}^{\,2}
                      \ge \tfrac12 n(\tfrac12)^2=n/8 .
\]
The bound already proved forces equality for the nearest $v$.
Such an $x$ always exists, for instance $x=\tfrac14\sum_j r_j$.
This completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\end{document}